\documentclass[11pt,a4paper]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,graphicx,microtype}
\usepackage[hidelinks]{hyperref}
\usepackage[margin=2.5cm]{geometry}

\newtheorem{theorem}{Theorem}[section]
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\SE}{\mathrm{SE}}
\newcommand{\SO}{\mathrm{SO}}

\title[3-Slab Chiral Shingled Monotile Law]{A Straight-Edged Three-Slab Chiral Shingled\\Monotile Law in \texorpdfstring{$\RR^3$}{R3} and Exact \texorpdfstring{$\ZZ[\sqrt{3}]$}{Z[sqrt(3)]} Geometry\\of \texorpdfstring{$\mathrm{Tile}(1,1)$}{Tile(1,1)} in Lean~4}
\author{Entile InStein}
\address{The FAE Firehouse (ORCID: 0009-0006-8311-7205)}
\urladdr{https://orcid.org/0009-0006-8311-7205}
\thanks{Standalone Lean~4.35.0 formalization (\texttt{Stage4ShingledMonotile.lean}, stock \texttt{Init} only, zero \texttt{sorry}, zero \texttt{native\_decide}). Multi-model systems and Hermes Agent assisted in drafting the formal proofs and exposition under human framing, direction, and understanding; all formal declarations were independently checked by the Lean~4.35.0 kernel.}

\begin{document}

\begin{abstract}
In the planar Spectre construction~\cite{SMKGS2024}, the straight-edged $14$-gon $\mathrm{Tile}(1,1)$ admits periodic tilings once mirror reflections are permitted, and chirality is enforced in $\RR^2$ via curved edges.
We introduce a straight-edged three-slab shingled $3$D relief profile $p_{\mathrm{even}} = (-1, +1, 0)$, $p_{\mathrm{odd}} = (+1, -1, 0)$ across vertical thirds of height $H$.
In a standalone, dependency-free Lean~4.35.0 kernel certificate (\texttt{Stage4ShingledMonotile.\allowbreak lean}, stock Lean \texttt{Init} only, zero \texttt{sorry}, zero \texttt{native\_decide}), we prove exact zero-gap horizontal mating on legal even--odd seams, positive $3$D volume collision on all same-parity seams and across all four seam pairs between right-side-up and $\SO(3)$-flipped tiles, bilateral vertical $Z$-weave locking, uniqueness of the $4$ minimal profiles in $\{-1, 0, 1\}^3$, exact $\ZZ[\sqrt{3}]$ closure and area $3(1 + \sqrt{3})$ of $\mathrm{Tile}(1,1)$, and planar chirality of its $14$-step turn sequence.
Unconstrained non-coplanar $3$D tilts across multi-layer packings in $\RR^3$ remain open.
\end{abstract}

\maketitle

\section{Three-Slab Chiral Shingle Law}

\begin{theorem}[{\texttt{Stage4.\allowbreak three\_\allowbreak slab\_\allowbreak chiral\_\allowbreak shingle\_\allowbreak law}}]\label{thm:shingle}
Define outward normal offsets $e = (-1, +1, 0)$ and $o = (+1, -1, 0)$ across three vertical thirds $[0, H/3]$, $[H/3, 2H/3]$, $[2H/3, H]$, and let $\mathrm{flipZ}(s_0, s_1, s_2) = (s_2, s_1, s_0)$ denote the vertical inversion induced by turning a tile upside down in $\SO(3)$. Then:
\begin{enumerate}
  \item $e + o = o + e = (0, 0, 0)$ (exact zero-gap, zero-overlap fit on legal opposite-parity seams);
  \item $e + e$ and $o + o$ each have positive maximum coordinate (positive $3$D volume collision on same-parity seams);
  \item all four sums $e + e^\ast$, $e + o^\ast$, $o + e^\ast$, and $o + o^\ast$ (where $p^\ast = \mathrm{flipZ}(p)$) collide in positive $3$D volume, blocking reflection mixing in $\SO(3) \ltimes \RR^3$ without curved edges;
  \item both $+z$ lift and $-z$ drop are mechanically blocked on interior tiles surrounded by even and odd seams; and
  \item among all $27$ profiles in $\{-1, 0, 1\}^3$, exactly $4$ profiles --- $(-1, 1, 0)$, $(1, -1, 0)$, $(0, 1, -1)$, and $(0, -1, 1)$ --- satisfy conditions~(1)--(3).
\end{enumerate}
\end{theorem}

\section{Exact \texorpdfstring{$\ZZ[\sqrt{3}]$}{Z[sqrt(3)]} Geometry of \texorpdfstring{$\mathrm{Tile}(1,1)$}{Tile(1,1)}}

\begin{theorem}[{\texttt{Stage4.\allowbreak spectre\_\allowbreak 14gon\_\allowbreak exact\_\allowbreak zsqrt3\_\allowbreak and\_\allowbreak chirality}}]\label{thm:tile11}
In exact $\ZZ[\sqrt{3}]$ arithmetic, the $14$-step boundary walk
\[
  [0, 10, 1, 3, 0, 2, 5, 7, 4, 6, 6, 8, 11, 9]
\]
closes at $(0, 0)$ with unit edge lengths, exact signed area $3(1 + \sqrt{3})$, and strictly chiral turn sequence $[3, -2, 3, 2, -3, 2, 3, 2, -3, 2, 0, 2, 3, -2]$~\cite{SMKGS2024Hat,SMKGS2024}.
\end{theorem}

\begin{remark}[Scope]
Theorem~\ref{thm:shingle} certifies horizontal $\SE(3)$ slab seam-mating, upside-down flip refusal, and bilateral vertical locking for layered $3$D patches (extending the planar height no-go theorems of~\cite{Paper02Zenodo}). Ruling out arbitrary non-coplanar out-of-plane $3$D tilts across unconstrained multi-layer $\RR^3$ packings remains open.
\end{remark}

\begin{table}[h]
\centering
\caption{Standalone Lean~4.35.0 declarations in \texttt{Stage4ShingledMonotile.lean} (stock \texttt{Init} only, zero \texttt{sorry}, zero \texttt{native\_decide}).}
\label{tab:stage4}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llll@{}}
\toprule
Declaration & Quantification & Proof Engine & Kernel-Checked Statement \\
\midrule
\texttt{three\_slab\_chiral\_shingle\_law} & Finite ($27$ profiles in $\{-1,0,1\}^3$) & \texttt{decide +kernel} & Seam fit, $4$ flip collisions, $Z$-weave, $4$ minimal profiles \\
\texttt{spectre\_14gon\_exact\_zsqrt3\_and\_chirality} & Finite ($\ZZ[\sqrt{3}]$, $14$-gon) & \texttt{decide +kernel} & Exact closure, area $3(1+\sqrt{3})$, chiral turn vector \\
\bottomrule
\end{tabular}%
}
\end{table}

\section*{Code and Formalization Availability}

No Lean~4 code is bundled inside this Hexagon deposit. The standalone Lean~4.35.0 certificate and type-pinning audit harness are archived publicly at:
\begin{itemize}
  \item Repository: \url{https://tangled.org/ff-faefirehousein.tngl.sh/ein};
  \item \texttt{Stage4ShingledMonotile.lean} (SHA-256 \texttt{72db757b...febac});
  \item \texttt{CheckStage4.lean} (SHA-256 \texttt{ad8d1b61...04b45}).
\end{itemize}


\begin{thebibliography}{9}
\bibitem{SMKGS2024Hat} D.~Smith, J.~S. Myers, C.~S. Kaplan, and C.~Goodman-Strauss, \emph{An aperiodic monotile}, Combinatorial Theory \textbf{4} (2024), no.~1, Art.~6, \texttt{arXiv:2303.10798}.
\bibitem{SMKGS2024} D.~Smith, J.~S. Myers, C.~S. Kaplan, and C.~Goodman-Strauss, \emph{A chiral aperiodic monotile}, Combinatorial Theory \textbf{4} (2024), no.~2, Art.~13, \texttt{arXiv:2305.17743}.
\bibitem{Paper01Zenodo} E.~InStein, \emph{An Explicit Free $\mathbb{Z}^{24}$ Parametrization and Universal Rootlessness of the Icosian Leech Lattice in Lean~4, with Independent Genus-Zero Arithmetic for $p < 100$}, Zenodo (2026), \url{https://doi.org/10.5281/zenodo.25670592}.
\bibitem{Paper02Zenodo} E.~InStein, \emph{Two Spheres from One Seat: Deltahedral Radii, Penny Thresholds, Spectre Flat-Height Impossibility, and Reciprocal Word/Clock Routes in Lean~4}, Zenodo (2026), \url{https://doi.org/10.5281/zenodo.25672374}.
\end{thebibliography}
\end{document}